\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newcommand{\C}{\mathbb{C}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\sha}[1]{\allowbreak\texttt{\footnotesize #1}\allowbreak}
\author{Greg D. Partin\\Emergent Physics Lab\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 4, 2027 --- Credit edition 1.2}
\title{Ordered exclusion records and Bell bounds from cubical spin readouts\\
\large Formal derivations and limits on the C19 lattice}
\begin{document}\maketitle
\begin{abstract}
Two constructions within the unchanged two-field C19 model separate an alternating algebraic diagnostic from a physically recorded event. At fixed momentum in one positive-energy Dirac copy, the composition of two weighted cubical raising operators vanishes exactly when the second spin column is complex-proportional to the nonzero first. An ordered pair of free launches realizes a determinant record with coefficient $128h^6$, but repeating an input does not force the matter field itself to vanish. A different single-history preparation supplies a nonzero alternating joint spin table for unequal shell energies. Normalized joint weights give balanced marginals and correlation $-\mathbf a\cdot\mathbf b$, attaining the sharp CHSH value $2\sqrt2$. In contrast, bounded readouts from separated local histories under a common preparation average satisfy $|S|\le2$. These exact Lean 4 results are accepted in two distinct LeanPool projects. Version 1.1 adds a finite two-qubit density-matrix and partial-trace realization of the native singlet, contrasts pure Bell states with a correlated product mixture, and connects the fixed-shell ordered exclusion record to the antisymmetric sector of the completed two-factor Hilbert tensor product. The latter connection is an exact zero/nonzero equivalence to an antisymmetrized full-word pair; it is not an equality of the signed record with a probability. Both extensions were accepted in LeanPool PR 1877. They do not derive a physical occupation limit, arbitrary-degree particle statistics, two separated detector clicks, or nonlinear dynamical creation of entanglement.
\end{abstract}
\textbf{Keywords:} C19 lattice; exterior algebra; Pauli exclusion; Bell--CHSH; spin; reduced density matrices; permutation sectors; formal verification.
\section{Native fields and exact evolution}
The declared V3.7 model uses two complex triples $\Psi_x,\chi_x\in\C^3$ at each site $x\in\mathbb Z^3$. The directed C19 neighborhood contains six face displacements of weight $2$ and twelve edge displacements of weight $1$, with no body diagonals. Let $\chi_0=\kappa=19$, with kinetic weighting $B=1$, and work in dimensionless lattice units. Put
\begin{align}
 \rho_\Psi(x)&=\norm{\Psi_x}^2,\quad \rho_\chi(x)=\norm{\chi_x}^2,\quad W_x=\chi_x\wedge\Psi_x,\\
 (Lf)_x&=\sum_d w_d(f_x-f_{x+d}),\\
 A_c(u)&=c\wedge u,\qquad A_c^\dagger=\text{Hermitian adjoint of }A_c.
\end{align}
The wedge is expressed in the ordered components $(01,02,12)$. The potential's site gradients are
\begin{align}
 G_\Psi(x) &= (\rho_\Psi+\rho_\chi)\Psi_x
       +\frac{2}{361} A_{\chi_x}^\dagger (LW)_x,\\
 G_\chi(x)&=\left[\rho_\Psi+
  \frac{3(\rho_\chi-361)^5}{19^8}\right]\chi_x
       -\frac{2}{361}A_{\Psi_x}^\dagger(LW)_x+2(L\chi)_x .
\end{align}
For $F=\Psi,\chi$ the synchronous centered update is
\begin{equation}
 F_{n+1}(x)=2F_n(x)-F_{n-1}(x)-h^2G_F(q_n;x),\quad q_n=(\Psi_n,\chi_n).
 \label{eq:update}
\end{equation}
Two initial layers determine the subsequent history exactly. No collapse, sampling, or supplementary evolution equation is appended. The force and uniqueness statements are imported from the pinned C19 action and Born derivation. All conclusions refer to this model and the indicated preparations.

\section{Fixed-shell exclusion algebra}
Fix a momentum $k$ and either of the two positive-energy cubical Dirac copies. A mode in this sector is represented uniquely by two complex spin coordinates $u=(u_0,u_1)$; the complete positive-energy word is recovered from that coordinate system. Weighted cubical raising operators act on eight corner coordinates interpreted as exterior coordinates of three active axes. For weights $a,b$, the signed insertion rule implies $R_aR_b=-R_bR_a$: interchanging two distinct insertions changes insertion parity by one. With a unit root entry, the two-bit contribution reproduces the native C19 area Laplacian. This relates the exterior operation to the area used by the stencil.
On the fixed shell, the vanishing criterion is
\begin{equation}
 R(u)R(v)=0\quad\Longleftrightarrow\quad
 v\in\C u,\qquad u\ne0 .
\end{equation}
The opposite-spin partner of a nonzero $u$ is independent of $u$ and thus gives a nonzero pair operator. The relevant alternating scalar is $D(u,v)=u_0v_1-u_1v_0$. In particular $D((1,0),(1,0))=0$, $D((1,0),(0,1))=1$, and reversing the latter pair gives $-1$. This original criterion is a statement about a fixed sector, not arbitrary momenta. Section~\ref{sec:binary} supplies the separate two-factor Hilbert-space comparison added in this revision.

\subsection{Ordered launches and classification}
Two explicitly specified paths meet at a common site. Evaluating consecutive matter samples at layers two and three and applying the cubical contraction gives the component-$6$ readout
\begin{equation}
 \mathcal R_h(u,v)=128 h^6D(u,v)w_0
\end{equation}
for root entry $w_0$, taken as $1$ in the normalized experiment. For $h>0$, every complex bilinear scalar test $T$ on this fixed spin sector satisfying $T(u,u)=0$ is a unique scalar multiple of $\mathcal R_h$. Bilinearity gives $T(e_j,e_j)=0$, and expansion at $e_0+e_1$ gives $T(e_1,e_0)=-T(e_0,e_1)$; the two mixed terms therefore determine the coefficient. The nonzero $h^6$ normalization makes it unique. At $h=0$ the launch record degenerates.

Repeating a nonzero spin input yields a vanishing ordered record while retaining a nonzero matter difference relative to a one-launch control. Nor can a predicate of the entire free history initialized only from the summed input word reproduce the pair classification for every pair of fixed positive size. Distinct decompositions can have the same total and different alternating pair behavior; determinism then makes their summed histories indistinguishable. A single weighted raise cannot serve as a universal occupied-state rejection rule on the full fixed Dirac word. These are explicit obstructions to interpreting the algebra as a dynamical zero-or-one occupation law.

\section{An alternating singlet from one joint history}
For the Bell construction, prepare two extended positive-energy modes at momenta $k,l$ with unequal shell energies $E(k)\ne E(l)$ and $h>0$. The initialized layer pair includes the native acceleration required by the centered launch velocity. Both modes pass the positive-energy readout at launch. The selected two-time matter area yields, at the origin and unit root, the scalar
\begin{equation}
 c=i h\{E(k)-E(l)\}+\frac{h^2}{2}\{S(k)-S(l)\},
\end{equation}
where $S$ denotes the C19 transport symbol in that launch. Its imaginary part is nonzero under the energy hypothesis. Signed cubical operations applied to the same word give $(0,c,-c,0)$ in the ordered spin basis. Division by joint norm produces the singlet ray
\begin{equation}
 |\mathcal S\rangle=
 \frac{|\uparrow\downarrow\rangle-|\downarrow\uparrow\rangle}{\sqrt2}
\end{equation}
up to common phase. A nonzero antisymmetric two-by-two array has rank two and cannot be a product of two individual spin columns.

The only nonzero table whose complex line is preserved by simultaneous cubical spin turns is a singlet. The linear equivariant projection onto invariant tables that fixes those tables is unique: averaging the identity and three simultaneous half-turns supplies that projection. The existing contraction is proportional to it for unit root. Retaining ordered products instead of their difference is another choice of information; symmetry alone does not compel an apparatus to select the alternating readout.

\subsection{Origin control}
Comparing joint evolution with the sum of isolated evolutions changes the second matter sample at the origin by $-h^2\Psi_1/2$. That difference is parallel to the first sample, so its contribution to the alternating two-time expression vanishes. The initialized layers already contain the normalized singlet ray. This control shows that the interaction in this preparation did not create the alternating pattern from a previously vanishing record. Dynamical creation of separated entanglement is not established.

\section{Two distinct CHSH calculations}
For unit spin axes $\mathbf a,\mathbf b$, expansion in the complete spin bases gives normalized squared weights
\begin{equation}
 p_{st}(\mathbf a,\mathbf b)=
   \frac{1-st\,\mathbf a\cdot\mathbf b}{4},\quad s,t\in\{-1,1\}.
\end{equation}
The weights are nonnegative and sum to one; $\sum_t p_{st}=\sum_s p_{st}=1/2$. Their signed contrast is $E(\mathbf a,\mathbf b)=\sum_{st}stp_{st}=-\mathbf a\cdot\mathbf b$. At $60^\circ$, equal-sign weights total $1/4$ and unequal-sign weights total $3/4$. These are joint intensities, not measured counts.
The CHSH combination $S=E(\mathbf a_0,\mathbf b_0)+E(\mathbf a_0,\mathbf b_1)+E(\mathbf a_1,\mathbf b_0)-E(\mathbf a_1,\mathbf b_1)$ satisfies
\begin{equation}
 |S|\le\norm{\mathbf b_0+\mathbf b_1}+\norm{\mathbf b_0-\mathbf b_1}
 \le2\sqrt2 .
\end{equation}
Choosing $\mathbf a_0=\mathbf e_1,\mathbf a_1=\mathbf e_2$ and $\mathbf b_0=(\mathbf e_1+\mathbf e_2)/\sqrt2,\mathbf b_1=(\mathbf e_1-\mathbf e_2)/\sqrt2$ attains $-2\sqrt2$.

In the local-history comparison, agreement of both initial layers throughout a detector's backward C19 dependency cone implies agreement of its entire subsequent local record through the specified read time. This follows by shrinking the agreement region by one stencil step at each update. If the remote setting leaves both initial layers equal throughout that past, the local record, including memory, cannot change with the remote setting. For each preparation $\lambda$, let local outputs be $A_0,A_1,B_0,B_1\in[-1,1]$. Then
\begin{align}
 |A_0(B_0+B_1)+A_1(B_0-B_1)|
 &\le |B_0+B_1|+|B_0-B_1|\\
 &=2\max(|B_0|,|B_1|)\le2 .
\end{align}
A common nonnegative normalized preparation average preserves this sharp bound. Comparing four target joint correlations with any such separated model, the score difference is at least $2\sqrt2-2$. The sum of four absolute entry discrepancies bounds that score difference, so at least one entry differs by $(\sqrt2-1)/2\simeq0.2071$ or more. These findings are consistent with Bell and CHSH \cite{bell,chsh}. Setting-dependent sampling or a remote setting within the dependency cone would change premises; neither is silently introduced.

\section{Density matrices and independent partial traces}
\label{sec:density}
The earlier joint-weight calculation is extended here by a matrix representation on the actual finite coordinate carrier $I=\{0,1\}\times\{0,1\}$. For any complex $q$ with $|q|^2=1/2$, define the two normalized vectors and their densities
\begin{align}
 \phi_q &=q(|00\rangle+|11\rangle), & \rho_\phi&=\phi_q\phi_q^\dagger,\\
 s_q &=q(|01\rangle-|10\rangle), & \rho_s&=s_qs_q^\dagger.
\end{align}
Here the adjoint is the ordinary matrix conjugate transpose. The code uses the independent Tau Ceti matrix partial-trace API and Mathlib matrix positivity and rank. In particular, both densities are positive semidefinite and have trace one, and
\begin{equation}
 \operatorname{Tr}_1\rho_\phi=\operatorname{Tr}_2\rho_\phi=
 \operatorname{Tr}_1\rho_s=\operatorname{Tr}_2\rho_s=\tfrac12 I_2 .
 \label{eq:reduced}
\end{equation}
The partial traces are actual matrix operations, not an independently assigned marginal table. The reduced rank is two. In contrast, the reduction of a vector product $u\otimes v$ has rank at most one, proving that neither $\phi_q$ nor $s_q$ is a product vector. The hypothesis $|q|^2=1/2$ is used throughout these normalized-state conclusions.

A classical mixture supplies a discriminating control rather than a general entanglement criterion. Define
\begin{equation}
 \rho_{\rm mix}=\tfrac12 |00\rangle\langle00|+\tfrac12 |11\rangle\langle11|.
\end{equation}
Each product term is built from positive, trace-one, rank-one computational-basis densities. The mixture is positive, trace one, and has the same two reductions as (\ref{eq:reduced}). Its two computational-basis diagonal probabilities agree with those of $\rho_\phi$, but the matrices differ; the coherent $00,11$ off-diagonal entry distinguishes them. With $X$ and $Z$ the existing Pauli matrices, the exact trace tests are:
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
State & Nonzero $Z$-basis weights & $\operatorname{Tr}(\rho\, Z\otimes Z)$ & $\operatorname{Tr}(\rho\, X\otimes X)$\\
\midrule
$\rho_\phi$ & $p_{00}=p_{11}=1/2$ & $+1$ & $+1$\\
$\rho_s$ & $p_{01}=p_{10}=1/2$ & $-1$ & $-1$\\
$\rho_{\rm mix}$ & $p_{00}=p_{11}=1/2$ & $+1$ & $0$\\
\bottomrule
\end{tabular}\end{center}
The mixture's $Z\otimes Z$ value follows directly from the proved diagonal weights and the diagonal $Z$ operator. The independent Lean control explicitly verifies the mixture's $X\otimes X$ value. Thus identical local reductions, and even identical weights in a given joint basis, need not identify the joint density. This is a finite-state distinction, not a claim that every mixed state with maximally mixed marginals is separable or entangled.

\subsection{Native singlet comparison}
For an eight-corner word $W$ with $W_6\ne0$, the existing normalized native vector $n(W)$ is $s_q$ for $q=\operatorname{unit}(W)_{01}$, with $|q|^2=1/2$. The new native density is $\rho_N(W)=n(W)n(W)^\dagger$. Hence it obeys (\ref{eq:reduced}), is positive semidefinite with unit trace, is generated by a nonproduct vector, has only the two opposite computational-basis outcomes, and has $X\otimes X$ and $Z\otimes Z$ expectations $-1$. More generally, for any joint matrix $M$, the exact identity
\begin{equation}
 \mathrm{Re}\,\operatorname{Tr}(\rho_N(W)M)=\operatorname{expectation}(W,M)
\end{equation}
connects the existing native quadratic-form convention to the ordinary trace. For local matrices $A,B$ the joint expectations of $A\otimes I_2$ and $I_2\otimes B$ are respectively $\mathrm{Re}\operatorname{Tr}(A)/2$ and $\mathrm{Re}\operatorname{Tr}(B)/2$ when $W_6\ne0$. The live family established in the accepted module takes $h,t>0$, momenta $(t,0,0)$ and $(-2t,0,0)$ and unit root: it proves nonzero component $6$, both reduced densities and the negative $Z\otimes Z$ score within the existing single-history construction. This extends the prior amplitude-level result without positing a detector sampling law or showing spatially separated events.

\section{Binary Hilbert-space permutation sectors}
\label{sec:binary}
The second extension works on the completion $K=\widehat{H\otimes_\C H}$ of the Hilbert tensor product for an arbitrary complex inner-product space $H$. The existing tensor commutation isometry extends to the flip $F$ on $K$, with $F^2=I$ and $F^\dagger=F$. Define
\begin{equation}
 P_+=\tfrac12(I+F),\qquad P_-=\tfrac12(I-F).
\end{equation}
Both are self-adjoint idempotents, $P_++P_-=I$ and $P_+P_-=P_-P_+=0$. Their ranges are actual closed subspaces, exactly the $+1$ and $-1$ eigenspaces of the flip. This is a two-factor result, independent of the dimension of $H$.

If a bounded complex-linear operator $A$ commutes with $F$, then it preserves both ranges and restricts to each as a bounded operator. Restricting does not change the vector expectation. Both cross-sector expressions vanish, and for any $x\in K$,
\begin{equation}
 \langle x,Ax\rangle=\langle P_+x,AP_+x\rangle+\langle P_-x,AP_-x\rangle .
\end{equation}
This identity is for vector expectations, not an assumption that every observable commutes with exchange, nor a new density-operator or superselection theorem. For pure factors $u,v\in H$, write $w_-=P_-(u\otimes v)$. The verified Gram identity is
\begin{equation}
 \norm{w_-}^2=\tfrac12\det\begin{pmatrix}
 \langle u,u\rangle & \langle u,v\rangle\\
 \langle v,u\rangle & \langle v,v\rangle
 \end{pmatrix}.
 \label{eq:gram}
\end{equation}
In particular $P_-(u\otimes u)=0$. The factor $1/2$ comes from the use of the orthogonal projector, not an additional normalization of a wedge.

\subsection{Native fixed-shell comparison}
For a fixed momentum $k$ and fixed positive-energy copy $b$ (the Boolean copy selector in Lean), take the complete word $U=\operatorname{fullMode}(b,k,u)$ and similarly $V$ for the second spin column $v$. Their antisymmetrized tensor is $P_-(U\otimes V)$. Equation (\ref{eq:gram}) equals one half of the existing native full-word Gram determinant. The accepted adapter establishes
\begin{align}
 P_-(U\otimes V)=0 &\Longleftrightarrow \operatorname{fullGram}(b,k,u,v)=0,\\
 R(u)R(v)=0 &\Longleftrightarrow P_-(U\otimes V)=0, \quad u\ne0,\\
 \mathcal R_h(u,v)\ne0 &\Longleftrightarrow P_-(U\otimes V)\ne0,
 \quad h>0,\ u\ne0.
\end{align}
The last equation uses the particular native shared-corner record of the ordered launches, with unit root. The accepted live control constructs the free history for $u$ and its opposite-spin partner, and proves that the equal-input antisymmetric tensor vanishes, while the partner tensor and native record are nonzero. The signed determinant record itself is not the norm squared in (\ref{eq:gram}); only the stated vanishing and nonvanishing criteria are equivalent. In particular, none of these equalities makes a repeated nonzero matter input vanish. The original summed-history obstruction still applies.

The distinction is significant: the native record is now connected to actual completed two-factor Hilbert-space sectors using standard tensor structure, but these results do not construct arbitrary-degree permutation sectors, Fock space, canonical anticommutation relations, or a spin-statistics theorem. Nor do they establish physical electron occupancy, localization, or an actual exclusive event. The binary sum-to-one identity does not extend to arbitrary permutation representations with other sectors.

\section{Formal certificates and reproduction}
LeanPool accepted exclusion in \href{https://github.com/LeanPool/lean-pool/pull/1511}{PR 1511}, merge \sha{3c51ce2acb316e4344448d6b2fa16361eeaee91c}, and Bell in \href{https://github.com/LeanPool/lean-pool/pull/1518}{PR 1518}, merge \sha{51313807534a39e058e6267ea2468b0e1b226f95}. Owner source snapshots: \href{https://github.com/gpartin/LeanBellDerivation/tree/4a50eb21eecf9b338ebbf20a9a1ce8cc22914aed}{\sha{4a50eb21eecf9b338ebbf20a9a1ce8cc22914aed}} and \href{https://github.com/gpartin/LeanBellDerivation/tree/cbc5b2f421c5ef5e0031e671ea9608c8883d2705}{\sha{cbc5b2f421c5ef5e0031e671ea9608c8883d2705}} respectively. The cards record MIT-source provenance and verified status.

\begin{center}\small
\begin{tabular}{@{}p{0.53\linewidth}p{0.42\linewidth}@{}}
\toprule
Declaration (prefix \texttt{C19Bell.}) & Role\\ \midrule
\texttt{CornerPair.exchange}, \texttt{CornerPair.bonds} & signed raising and native area\\
\texttt{CornerPair.full\_sector}, \texttt{CornerPair.live\_record} & fixed shell and ordered launch\\
\texttt{DirectExclusion.classification}, \texttt{DirectExclusion.comparison} & uniqueness and repeated launch\\
\texttt{Creation.no\_exclusion}, \texttt{CornerPair.no\_sum\_decision} & occupation/readout obstructions\\
\texttt{Trial.separated}, \texttt{memory\_bound} & causal independence and local bound\\
\texttt{CommonTurn.invariant\_iff}, \texttt{CommonTurn.unique\_project} & singlet ray and projection\\
\texttt{Origin.verdict} & joint/isolated control\\
\texttt{FixedPair.law}, \texttt{FixedPair.ceiling}, \texttt{FixedPair.bell}, \texttt{FixedPair.example\_family} & angular law, sharp bound and nonvacuity\\
\bottomrule
\end{tabular}\end{center}
The version 1.0 snapshots above reproduce the original results with their pinned Lean 4.36.0 environment and C19Core revision \sha{256162ba4119650411258c4776638458ad21a481}. The immutable previous edition is available at \href{https://doi.org/10.5281/zenodo.25642141}{doi:10.5281/zenodo.25642141}.

Version 1.1 adds the two existing card extensions accepted together in \href{https://github.com/LeanPool/lean-pool/pull/1877}{LeanPool PR 1877}, merge \sha{b328f9b2ec9d0054b6cc1529333af0357c0a809b}.

The \href{https://github.com/gpartin/LeanBellDerivation/tree/4f9ba92dd0e6b3832ef85b3dcf38afee9c5c35a0}{owner source revision} is \sha{4f9ba92dd0e6b3832ef85b3dcf38afee9c5c35a0}. Comparing the four new owner modules to their accepted versions gives 95 matching normalized declaration headers (definitions, abbreviations, public and private theorems); the pool modifies packaging, license notices, style and proof-script details, not these statement signatures. Selected exact declarations are listed below.

\begin{quote}\small\raggedright
\textbf{BellDensity.} \texttt{phi\_reductions}, \texttt{singlet\_reductions}, \texttt{phi\_state}, \texttt{singlet\_state} (normalized states and partial traces); \texttt{product\_reduction\_rank}, \texttt{phi\_not\_product}, \texttt{singlet\_not\_product} (nonproduct certificate); \texttt{mixture\_product\_convex}, \texttt{mixture\_reductions}, \texttt{mixture\_xx}, \texttt{mixture\_ne\_phi} (classical control).

\textbf{C19Bell.FixedPair.} \texttt{nativeDensity\_eq\_singlet}, \texttt{native\_reduced\_density}, \texttt{native\_density\_trace\_expectation}, \texttt{native\_reduced\_expectations}, \texttt{native\_density\_live\_example} (native density and trace bridge).

\textbf{C19Bell.PermutationSectors.} \texttt{symmetricProj\_starProjection}, \texttt{antisymmetricProj\_starProjection}, \texttt{projection\_sum}, \texttt{expectation\_partition}, \texttt{antisymmetricPair\_inner} (two-factor projections and Gram identity).

\textbf{C19Bell.TauCetiExclusion.} \texttt{native\_antisymmetric\_inner\_eq\_half\_fullGram}, \texttt{native\_pair\_zero\_iff\_antisymmetricPair\_zero}, \texttt{native\_record\_nonzero\_iff\_antisymmetricPair\_nonzero}, \texttt{native\_two\_particle\_sector\_control} (full-word Gram and native record bridge).
\end{quote}
For this revision, clone \url{https://github.com/gpartin/LeanBellDerivation}, check out the exact version 1.1 owner source pin, and run \texttt{lake build} and \texttt{python -X utf8 verify.py}. The manifest uses Lean 4.37.0, C19Core \sha{0604380407f4bf6806e378802ae226bcc0826383}, Tau Ceti \sha{8da081f38942c3b2b4930ac863f772106d6ef9d8} and Mathlib \sha{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}. The \href{https://github.com/gpartin/LeanBellDerivation/actions/runs/53490288774}{direct owner proof run 53490288774} succeeded at the exact source revision; PR 1877 records independent pool verification. The four owner modules are \texttt{BellDensity.lean}, \texttt{NativeBellDensity.lean}, \texttt{Exclusion/PermutationSectors.lean}, and \texttt{Exclusion/NativePermutationSectors.lean} under \texttt{LeanBellDerivation/}. The corresponding pool modules lie under \texttt{LeanPool/C19Bell/} and \texttt{LeanPool/C19Exclusion/}. These are exact identities and use no numerical tolerance. Author-source and accepted-pool versions retain their separate MIT and Apache 2.0 license notices.

Prior abstract tensor Bell-state reductions and the Schmidt decomposition are formalized by Winston Yin and Frank Koppens in AxQMLib (revision \sha{1bc3602193961227cad4f5fd3ae794fb584c05b6}, \texttt{BellReducedState} and \texttt{SchmidtDecomposition}); the accepted module credits that work. The present finite-coordinate carrier reuses the independent Tau Ceti matrix partial trace rather than reproducing AxQMLib's abstract API. The tensor flip likewise uses the existing Tau Ceti completed tensor construction. The contribution is the exact connection of these structures to the previously checked native readouts, not a claim to originate the established quantum-mechanical identities.

\section{Conclusion}
The contribution links alternating field records and fixed-shell exclusion algebra to the native update, contrasts a joint singlet with separated local histories, and now connects the readouts to actual finite-coordinate density matrices and completed binary Hilbert-space sectors. The partial-trace and coherent-versus-mixture controls distinguish local marginals from the joint density; the Gram bridge makes the native fixed-shell record's nonzero criterion agree with the antisymmetrized full-word tensor. Exterior anticommutation, singlet correlations, CHSH inequalities, partial traces and binary permutation sectors are established mathematical structures, not claimed discoveries. Physical occupancy limits, arbitrary-degree spin-statistics, localized separated particles, and probabilities of two exclusive detector events require additional results.
\section*{Acknowledgments and declaration}
This research is human-directed and AI-assisted. AI assistants contributed Lean implementation, refactoring, proof port and manuscript preparation. The formal statements and pinned revisions define the mathematical claims. Independent review of physical applicability is invited. LeanPool verification is not experimental validation or journal peer review. No new experimental data are reported. This manuscript is licensed under Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International (CC BY-NC-ND 4.0); the Lean software retains its separate MIT license.

\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. We specifically credit Vasily Ilin (GitHub: Vilin97) for the documented PR 1511 exterior-coordinate reuse and refactoring of the exclusion comparison, ordered-pair and record proofs. The original independent contributions already credited in this paper are preserved. PR 1877 records the later extension of the two existing Bell and exclusion cards, not an extra project or proof of measurement physics. Documented accepted review history: \href{https://github.com/LeanPool/lean-pool/pull/1511}{PR 1511} (2026-12-24 UTC, \href{https://github.com/LeanPool/lean-pool/commit/3c51ce2acb316e4344448d6b2fa16361eeaee91c}{3c51ce2a}); \href{https://github.com/LeanPool/lean-pool/pull/1877}{PR 1877} (2027-01-03 UTC, \href{https://github.com/LeanPool/lean-pool/commit/b328f9b2ec9d0054b6cc1529333af0357c0a809b}{b328f9b2}). Documented reviewer source: \href{https://github.com/LeanPool/lean-pool/commit/34b0792f4dff1a85c757c6593b6b3c409c6a745e}{34b0792f}. This attribution-only edition changes neither the mathematical statements nor the earlier manuscript proof pins.

\end{document}